\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=432pt,textheight=650pt,centering,
            headheight=14pt,headsep=16pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,58,88}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=linkink]{hyperref}
\hypersetup{
  pdftitle={Infinite deficiency indices for the third cosine mode of the W3 field at c = 2},
  pdfauthor={Kachon Ng},
  pdfsubject={Essential self-adjointness and energy cutoffs in quantum simulation of the spin-three field},
  pdfkeywords={Quantum computation, Hamiltonian simulation, vertex operator algebra, essential self-adjointness, W3 algebra, chiral conformal field theory}
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\W}{\mathcal W}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\DD}{\mathcal D}
\newcommand{\VV}{\mathcal V}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathcal N}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dom}{\operatorname{Dom}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\av}{\operatorname{av}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\wick}[1]{\bigl[#1\bigr]_{\mathrm W}}
\newcommand{\ord}[1]{\mathopen{:}#1\mathclose{:}}
\newcommand{\sump}{\sideset{}{'}\sum}
\newcommand{\sumpt}{\sum\nolimits^{\prime}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}

\title[Deficiency indices of a smeared spin-three field]%
{Infinite deficiency indices for the\\
 third cosine mode of the $\W_3$ field at $c=2$}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}

\begin{document}
\begin{abstract}
We give a negative answer to an open question of Carpi, Tanimoto and Weiner.
In the unitary $\W_3$ vacuum representation at central charge two,
the smeared spin-three field $W(g)$ need not be essentially self-adjoint
on $C^\infty(L_0)$ for smooth real $g$. In fact, for every
$g(\theta)=\cos(h\theta+\phi)$ with integer $h\ge1$ and real $\phi$,
the finite-energy and $L_0$-smooth restrictions have the same closure
and deficiency indices $(\infty,\infty)$.
For $g(\theta)=\cos(3\theta)$ we study quantum Hamiltonian simulation
with a cutoff on the conformal energy. Although the truncated generators
eventually agree on each fixed low-energy subspace, their strong
resolvent limit depends on the cutoff modulo six. The six limits are
distinct self-adjoint extensions. They give two vacuum return amplitudes
with identical derivatives of every order at zero. At a fixed time
in $(0,1]$, the consecutive cutoffs $6m+2$ and $6m+3$ give different
limiting probabilities in a Hadamard test on the vacuum. The vacuum
return probabilities also have distinct limits. The proof combines a
block Jacobi recurrence with an estimate on the lowering mode obtained by
$\SU(3)$ averaging and a double commutator in the $A_2$ lattice theory.
\end{abstract}
\maketitle

\section{Introduction}

One way to simulate an infinite-dimensional quantum system is to
compress its generator to the low-energy subspaces of a reference
Hamiltonian. Suppose that the compressed generators eventually agree
on each fixed low-energy subspace. If a quantum computer implements
each truncated evolution exactly, must the simulated dynamics converge
on low-energy inputs as the cutoff increases? In our example the
probability of returning to the vacuum at a fixed time has different
limits for the consecutive cutoffs $6m+2$ and $6m+3$.

For a densely defined symmetric operator $A$, Stone's theorem implies
that $-\ii\overline A$ generates a strongly continuous unitary group
if and only if $A$ is essentially self-adjoint. For the spin-three
field $W$ of the $\W_3$ algebra this criterion leads to a question of
Carpi, Tanimoto and Weiner. They proved a local energy bound for $W$
in unitary vacuum representations with $c\ge1$ \cite[\S4.3]{CTWlocal}.
Since $W$ has conformal dimension $d=3$, taking the second test
function to be zero in their Theorem~3.5 gives
essential self-adjointness of $W(f^2)$ on $C^\infty(L_0)$ for every
smooth nonnegative $f$ on the circle. They end \S4.3 with an open problem
\cite[\href{https://arxiv.org/pdf/2103.16475v5\#page=22}{p.~22 of the corrected preprint}]{CTWlocal}.
\begin{quote}
``We do not know whether $W(g)$ is essentially self-adjoint on
$C^\infty(L_0)$ for $g$, not of the form $f^{d-1}=f^2$ where $f$ is
a nonnegative function.''
\end{quote}
Does essential self-adjointness extend to every $g\in C^\infty(S^1,\RR)$?
We answer this question in the negative. At $c=2$ a counterexample is
$g(\theta)=\cos(3\theta)$, which changes sign and hence cannot be the
square of a real function.

Let $\HH$ be the Hilbert completion of the unitary $\W_3$ vacuum
module at central charge $2$, with conformal Hamiltonian $L_0$ and
unit vacuum $\Omega$. We use the normalization
\[
 W(z)=\sum_{n\in\ZZ} W_n z^{-n-3},\qquad
 W_n^\dagger=W_{-n},\qquad \norm{W_{-3}\Omega}^2=\tfrac23 ,
\]
where $\dagger$ denotes the adjoint on finite-energy vectors.
Our inner products are linear in the second variable. For $E\in\ZZ_{\ge0}$ write
\[
 \HH[E]=\ker(L_0-EI),\qquad
 \HH_{\mathrm{fin}}=\bigoplus_{E\ge0}^{\mathrm{alg}}\HH[E],
 \qquad \HH_\infty=C^\infty(L_0)=\bigcap_{n\ge1}\dom L_0^n .
\]
For $g(\theta)=\cos(3\theta)$ we obtain
\begin{equation}\label{eq:A}
 A=W(g)|_{\HH_{\mathrm{fin}}}=\tfrac12(W_3+W_{-3}).
\end{equation}

\begin{theorem}\label{thm:indices}
The operator $A$ satisfies
\[
 \dim\ker(A^*-\ii I)=\dim\ker(A^*+\ii I)=\infty .
\]
The mode sum in \eqref{eq:A} on $\HH_\infty$ has closure $\overline A$.
\end{theorem}

The equality of closures in Theorem~\ref{thm:indices} gives
$\bigl(W(g)|_{C^\infty(L_0)}\bigr)^*=A^*$. Thus $W(g)$ has deficiency
indices $(\infty,\infty)$ on the domain specified by Carpi, Tanimoto
and Weiner and admits infinitely many self-adjoint extensions.
The vacuum representation is strongly local \cite[Corollary~4.5]{CTWlocal}.
This commutation property for disjoint intervals therefore does not
imply essential self-adjointness for every real smearing.

\subsection*{Energy cutoffs and quantum simulation}
For a given self-adjoint Hamiltonian, a truncation bound controls
the error in approximating its dynamics on a prescribed set of inputs.
Tong, Albert, McClean, Preskill and Su prove such bounds for classes
of bosonic and lattice gauge systems \cite[Theorem~6]{TAMPS}.
Here $-\ii\overline A$ generates no unitary group. Can the cutoff
itself select a unique self-adjoint extension?

For integers $N\ge0$ let $P_N=\mathbf 1_{[0,N]}(L_0)$.
We regard $A_N=P_NAP_N$ as an operator on $\HH$ by extending it
by zero on $(I-P_N)\HH$. Since $A$ shifts the energy by $\pm3$,
\[
 A_NP_E=AP_E\qquad(N\ge E+3).
\]
Thus all sufficiently large truncations agree exactly on each
fixed input space $P_E\HH$. We call
$\ip{\Omega}{e^{-\ii tT}\Omega}$ the vacuum return amplitude of a
self-adjoint operator $T$.

\begin{theorem}\label{thm:limits}
The strong resolvent limit points of $(A_N)$ are six distinct
self-adjoint extensions $A^{(0)},\ldots,A^{(5)}$ of $A$.
For $0\le r\le5$ one has
\[
 A_{6m+r}\longrightarrow A^{(r)}
 \quad\text{in the strong resolvent sense}.
\]
The corresponding unitary groups converge strongly, uniformly on
compact time intervals. The vacuum return amplitudes have exactly
two subsequential limits as functions of time, one for $r=0,1,2$
and one for $r=3,4,5$. In fact
\begin{equation}\label{eq:gap}
 \delta=\sup_{|t|\le1}
 \left|\ip{\Omega}{(e^{-\ii t A^{(0)}}-e^{-\ii t A^{(3)}})\Omega}\right|>0 .
\end{equation}
\end{theorem}

The two limiting vacuum spectral measures are distinct by
\eqref{eq:gap}, yet they have identical moments of every order.
Indeed, every self-adjoint extension $T$ of $A$ satisfies
$T^n\Omega=A^n\Omega$ for all $n\ge0$, since $A$ preserves
$\HH_{\mathrm{fin}}$. Likewise $A_N^n\Omega=A^n\Omega$ for $N\ge3n$.
Thus the two return amplitudes have identical derivatives of every
order at zero.

Corollary~\ref{cor:hadamard} shows how to detect this difference
at a fixed time $t_*\in(0,1]$. In a Hadamard test with the vacuum
as input, the two limiting probabilities of observing zero differ by
$\delta/2$. This gap persists if the error in the evolved vacuum vector
tends to zero with the phase fixed relative to the identity branch.
Even without a controlled evolution, the probabilities of returning
to the vacuum have distinct limits at the same time.

For any fixed self-adjoint extension $\widetilde A$, the low-energy
error obeys
\begin{equation}\label{eq:obstruction}
 \limsup_{N\to\infty}\sup_{|t|\le1}
 \norm{(e^{-\ii t A_N}-e^{-\ii t\widetilde A})P_3}
 \ \ge\ \delta/2 .
\end{equation}
Apply the triangle inequality to \eqref{eq:gap} and use
$P_3\Omega=\Omega$. Now set $Q_N=P_N-P_{N-3}$ for $N\ge3$.
The bound \eqref{eq:obstruction} persists if $A_N$ is replaced by
$A_N+B$ and the supremum also ranges over $B=B^*=Q_NBQ_N$ with
$\norm{B}\le N^2$, since $B=0$ is admissible.

There is a scalar precedent for these limits. In the symmetric
indeterminate Hamburger moment problem, two sequences of Pad\'e
approximants converge to the transforms of different measures
\cite[Theorem~5.30]{Simon}. For higher-order squeezing of a single
oscillator, the residue classes of the occupation number give scalar
Jacobi matrices \cite{FBL,Nagel}. Ashhab, Fischer, Lonigro, Braak
and Burgarth \cite[Theorem~IV.2 of the preprint]{AFLBB} obtained
different unitary dynamics along two sequences of truncations.
Teretenkov \cite[Proposition~2]{Ter} describes the independent
parity choices in those classes. For \eqref{eq:A} the energy
multiplicities are unbounded. The off-diagonal blocks are rectangular,
and the proof must control matrices of growing size.

\subsection*{The main estimate}
Set
\begin{equation}\label{eq:D}
 \DD=L_0^2+2\sum_{r>0}L_{-r}L_r,\qquad
 D(u)=\ip{u}{\DD u}.
\end{equation}
All identities between modes will be used on finite-energy vectors.
On this domain the commutation relations give
\begin{equation}\label{eq:comm}
 [W_3,W_{-3}]=3\DD+8L_0+\tfrac23 I .
\end{equation}
We verify the coefficients in Section~\ref{sec:currents}.
The main estimate controls the lowering mode by the form
\eqref{eq:D} in this commutator.

\begin{proposition}\label{prop:mode}
There exist $0<\beta<1/2$ and $E_0$ such that
\begin{equation}\label{eq:mode}
 \norm{W_3u}^2\le\beta E D(u)
 \qquad (u\in\HH[E],\ E\ge E_0).
\end{equation}
\end{proposition}

A quadratic energy bound for $W_3$ gives only $\norm{W_3u}^2=O(E^4)$
on unit vectors, whereas the elementary lower bound for $E D(u)$
is $E^3$. The coefficient in \eqref{eq:mode} also matters.
At energy $E=3k+j\ge3$, with $0\le j\le2$, any vector
orthogonal to $W_{-3}\HH[E-3]$ can start a formal solution of
the deficiency equation. We choose each subsequent component of least norm.
The resulting estimate compares $\norm{u_{k+1}}^2$ with
$\norm{u_{k-1}}^2$. Section~\ref{sec:jacobi} shows how this
two-step recurrence leads to the restriction $\beta<1/2$.

We prove \eqref{eq:mode} on a larger space. In the realization by two
currents, applying one current to a vector can take it outside the
$\W_3$ vacuum module. The $A_2$ lattice theory contains all these
vectors and carries an $\SU(3)$ action fixing $W$. We compute the group
average of a weighted sum of squared current norms in terms of
$D(u)$ and $E\norm{u}^2$. In Sections~\ref{sec:comparison} and
\ref{sec:cancellation} we apply the current energy identity to
$W_3u$ and compute a double commutator with the oscillator number.
Both calculations produce shifted sums of squared norms of
quadratic fields. Reindexing their difference reduces it to
lower-order terms. The resulting margin in \eqref{eq:mode} persists
for every fixed positive frequency. This gives an extension of
Theorem~\ref{thm:indices} to all single harmonics
(Corollary~\ref{cor:frequencies}). Each of these functions changes
sign and has support $S^1$. These examples do not decide whether
essential self-adjointness holds for all nonnegative $g$ or for all
real $g$ supported in a proper arc.

Section~\ref{sec:limits} returns to the cutoffs. The grading in
each energy class modulo three determines the limiting Cayley
transforms. A growth estimate for a deficiency vector distinguishes
the vacuum amplitudes on the time interval in \eqref{eq:gap}.
We then use the same grading to compute the outcome probabilities
of the Hadamard test.

\section{Square-summable solutions of a block recurrence}\label{sec:jacobi}

Let $\KK=\bigoplus_{k\ge0}\KK_k$ be an orthogonal sum of
finite-dimensional Hilbert spaces and let
$B_k\colon\KK_k\to\KK_{k+1}$. On the algebraic sum define
\begin{equation}\label{eq:Jacobi}
 (Su)_k=\tfrac12(B_{k-1}u_{k-1}+B_k^*u_{k+1}),\qquad
 \KK_{-1}=\{0\},\quad B_{-1}=0 .
\end{equation}
We allow zero spaces at the start of the sequence. Write
\[
 G_k=B_k^*B_k,\qquad R_k=B_{k-1}B_{k-1}^*,\qquad C_k=G_k-R_k .
\]
The following lemma gives both the summability criterion and the
dependence on the spectral parameter needed for the cutoffs.

\begin{lemma}\label{lem:recurrence}
Suppose $G_k$ is invertible for every $k$ and, for all sufficiently
large $k$,
\begin{equation}\label{eq:conditions}
 C_k\ge a k^2 I,\qquad R_k\le b k C_k ,
 \qquad a>0,\quad 0<b<\tfrac12 .
\end{equation}
Then $\dim\ker(S^*-zI)=\sup_k\dim\KK_k$ for each $z\in\CC$, with
Hilbert space dimension on the left. Given a unit vector $v\in\KK_0$,
for each $y\ge1$ one can choose $u(\ii y)\in\ker(S^*-\ii y I)$
with $u_0(\ii y)=v$ and
\begin{equation}\label{eq:growth}
 \norm{u(\ii y)}\le C(1+y)^M e^{\tau y},\qquad
 \tau=\pi\sqrt{2/(3a)} ,
\end{equation}
where $C,M$ are independent of $y$.
\end{lemma}

\begin{proof}
Testing against vectors supported in one summand shows that $S^*$
acts by the rows in \eqref{eq:Jacobi}. Its domain consists of the
vectors in $\KK$ for which the sequence of row sums is in $\KK$.
Sufficiency follows by testing against finite sums.

\smallskip
\noindent\emph{Least-norm continuation.}
Fix $z$ and a level $j$. Set $u_k=0$ for $k<j$, take
$u_j\in\ker B_{j-1}^*$, and for $k\ge j$ set
\begin{equation}\label{eq:lift}
 u_{k+1}=B_kG_k^{-1}(2zu_k-B_{k-1}u_{k-1}).
\end{equation}
This solves the $k$th row of $S^*u=zu$ formally.
It is the solution of least norm for the next component, since
$B_k^*B_kG_k^{-1}=I$ and $\ran B_k=(\ker B_k^*)^\perp$. The choice at $j$ also satisfies the row at
$j-1$ if $j>0$.

\smallskip
\noindent\emph{Summability and dimension.}
Choose $2b<\eta<1$. For $k\ge\max\{j,2\}$ sufficiently large
that \eqref{eq:conditions} holds, put $q_k=bk/(bk+\eta)$. Splitting $C_k$ into $\eta C_k$ and
$(1-\eta)C_k$ gives
\[
 G_k\ge q_k^{-1}R_k+(1-\eta)ak^2 I.
\]
Thus the row operator
\[
 G_k^{-1/2}\big[\,q_k^{-1/2}B_{k-1}\quad
                       \sqrt{(1-\eta)a}\,kI\,\big]
\]
is a contraction, since its product with its adjoint is bounded
by $I$. Apply it to $(-\sqrt{q_k}u_{k-1},\,2zu_k/(\sqrt{(1-\eta)a}\,k))$.
Since $B_kG_k^{-1/2}$ is an isometry, $d_k=\norm{u_k}^2$ satisfies
\begin{equation}\label{eq:decay}
 d_{k+1}\le q_kd_{k-1}+\frac{4|z|^2}{(1-\eta)ak^2}d_k .
\end{equation}
Fix $1<s<\eta/(2b)$. By \eqref{eq:decay}, $(k+1)^s d_{k+1}$ is
bounded by $\max\{(k-1)^s d_{k-1},k^s d_k\}$ times
\begin{equation}
 q_k\left(\frac{k+1}{k-1}\right)^s+
 \frac{4|z|^2}{(1-\eta)ak^2}\left(\frac{k+1}{k}\right)^s
 =1-\frac{\eta/b-2s}{k}
     +O\left(\frac{1+|z|^2}{k^2}\right).                         \label{eq:induct}
\end{equation}
It is eventually less than one. Hence $d_k=O_z(k^{-s})$ for each
fixed initial vector. The factor $2s$ comes from the step from $k-1$
to $k+1$ and accounts for the restriction $b<1/2$.

Taking bases of the initial spaces $\ker B_{j-1}^*$ for $0\le j\le m$
produces independent solutions, by considering the earliest nonzero
component of a linear combination. Since each $B_k$ is injective,
their number is
$\sum_{j=0}^m\dim\ker B_{j-1}^*=\dim\KK_m$.
If the dimensions are unbounded, separability gives the asserted
dimension. Otherwise they stabilize. Every formal solution is obtained
by adding a vector of $\ker B_k^*$ to the right side of
\eqref{eq:lift} at each step, and these kernels vanish after
stabilization. This gives the matching upper bound.

\smallskip
\noindent\emph{Growth in the spectral parameter.}
For \eqref{eq:growth}, take $j=0$, $u_0=v$, $z=\ii y$.
The important feature of \eqref{eq:lift} is that $u_k$ belongs to
$\ran B_{k-1}$ for $k\ge1$. Let $\Pi_k$ be the projection onto this
range. For all sufficiently large $k$, put $h_k=a(k-1)^2$.
Since $G_{k-1}\ge C_{k-1}\ge h_k I$, the nonzero singular values of
$B_{k-1}$ are at least $\sqrt{h_k}$. Therefore
$R_k\ge h_k\Pi_k$. As $C_k\ge h_k I$, for $0\le\epsilon<1$ we have
\[
 G_k\ge (1-\epsilon)R_k+(1+\epsilon)h_k\Pi_k .
\]
As before, the row
$G_k^{-1/2}[\,\sqrt{1-\epsilon}\,B_{k-1}\quad
\sqrt{(1+\epsilon)h_k}\,\Pi_k\,]$ is a contraction.
Since $\Pi_ku_k=u_k$, we get
\[
 d_{k+1}\le\frac{d_{k-1}}{1-\epsilon}
              +\frac{x_k}{1+\epsilon}d_k,\qquad x_k=\frac{4y^2}{h_k}.
\]
Set $\epsilon=x_k/(3+x_k)$, $\lambda_k=1+2x_k/3$ and
$M_k=\max\{d_k,\lambda_k d_{k-1}\}$. Then
\[
 d_{k+1}\le(1+x_k/3)\left(d_{k-1}+\frac{x_k}{\lambda_k}d_k\right)
 \le\frac{(1+x_k/3)(1+x_k)}{\lambda_k}M_k\le\lambda_k M_k .
\]
The last inequality uses
$\lambda_k^2-(1+x_k/3)(1+x_k)=x_k^2/9$.
Since $\lambda_{k+1}\le\lambda_k$, we obtain $M_{k+1}\le\lambda_k M_k$.

The initial components are polynomials in $y$ by \eqref{eq:lift}.
The logarithm of the product of the $\lambda_k$ for large $k$
is bounded by
\[
 \int_0^\infty\log\left(1+\frac{8y^2}{3a t^2}\right)\,\dd t
       =2\pi y\sqrt{2/(3a)} ,
\]
by monotonicity and integration by parts. This bounds $\sup_k d_k$
by a polynomial times $e^{2\tau y}$. Finally, \eqref{eq:induct}
gives the weighted induction for all
$k\ge K=\lceil C_0(1+y^2)\rceil$ with $C_0$ sufficiently large,
independent of $y$. Thus $d_k\le(K/k)^s\sup_\ell d_\ell$
for $k\ge K$. Summing the two ranges gives
$\sum_k d_k\le C_s K\sup_\ell d_\ell$, proving \eqref{eq:growth}.
\end{proof}

\subsection*{Application to the spin-three field}
Since $[L_0,W_n]=-nW_n$, each subspace
\begin{equation}\label{eq:blocks}
 \HH_j=\bigoplus_{k\ge0}\HH[3k+j]\qquad(j=0,1,2)
\end{equation}
reduces $A$. Fix $j$ and set $\KK_k=\HH[3k+j]$,
$B_k=W_{-3}|_{\KK_k}$. Then \eqref{eq:Jacobi} represents $A$ on
the finite-energy vectors of $\HH_j$. By \eqref{eq:comm},
$C_k$ is the restriction of $3\DD+8L_0+\frac23 I$. Thus $G_k$
is invertible and $C_k\ge 27 k^2 I$. By Proposition~\ref{prop:mode},
for any $\beta<b<1/2$ and all sufficiently large $k$,
\[
 R_k\le\beta(3k+j)\DD|_{\KK_k}
      \le \beta(k+j/3) C_k \le b k C_k .
\]
We may therefore take $a=27$ in Lemma~\ref{lem:recurrence}.
We will show that the dimensions in each class are unbounded.
For $j=0$ and $v=\Omega$ we have $2\tau=2\pi\sqrt2/9<1$ in
\eqref{eq:growth}. This strict inequality will distinguish the
vacuum amplitudes on $[-1,1]$ by their Laplace transforms.

\section{The cubic field and a lattice average}\label{sec:currents}

\subsection{Two currents}
Use two real orthonormal Heisenberg currents
$J^a(z)=\sum_{n\in\ZZ}J_n^a z^{-n-1}$, $a=1,2$, with
\[
 [J_m^a,J_n^b]=m\delta_{ab}\delta_{m+n,0} I,\qquad
 (J_n^a)^\dagger=J_{-n}^a .
\]
Unless otherwise indicated, the index $a$ runs from $1$ to $2$.
A dot denotes summation over these two coordinates.
In the vacuum Fock space, the creation operators $J_{-m}^a$
act by multiplication by $x_m^a$ on polynomials, the positive modes
$J_m^a$ by $m\partial_{x_m^a}$ for $m>0$, and $J_0^a$ by zero.
The constant polynomial $1$ is the vacuum.

The mode $X_n$ of a field of weight $h_X$ multiplies $z^{-n-h_X}$,
so $(\partial X)_n=-(n+h_X)X_n$. We use $\sim$ to indicate equality
of singular parts of operator products. With $v=z-w$, taking
residues gives
\begin{equation}\label{eq:residues}
 X(z)Y(w)\sim\sum_{j\ge1}\frac{C_j(w)}{v^j}
 \quad\Longrightarrow\quad
 [X_m,Y_n]=\sum_{j\ge1}\binom{m+h_X-1}{j-1}(C_j)_{m+n}.
\end{equation}
Indeed the residue at $z=w$ selects the term of degree $j-1$ in
the expansion of $z^{m+h_X-1}$ in $v$.
The notation $\ord{XY}$ denotes the regular coefficient of degree
zero in $X(z)Y(w)$. We distinguish this product from Wick ordering
$\wick{\cdot}$ in the individual currents, which puts all negative
indices on the left. The zero modes $J_0^a$ commute with all the
$J_m^b$. The usual splitting into creation and annihilation parts
of $X$ gives
\begin{equation}\label{eq:normal}
 (\ord{XY})_0=
 \sum_{n\le-h_X} X_nY_{-n}+\sum_{n>-h_X}Y_{-n}X_n .
\end{equation}

For the harmonic cubic $\Phi(x,y)=(x^3-3xy^2)/6$, set
\begin{equation}\label{eq:poly}
 T=\tfrac12\wick{J\cdot J},\qquad
 W=\wick{\Phi(J)},\qquad F^a=\wick{(\partial_a\Phi)(J)} .
\end{equation}
The modes $L_n$ of $T$ generate the Virasoro algebra at $c=2$. In particular
\begin{equation}\label{eq:sugawara}
 L_0=\tfrac12 J_0\cdot J_0+\sum_{m>0}J_{-m}\cdot J_m,\qquad
 [L_r,J_m^a]=-mJ_{r+m}^a .
\end{equation}
The formula for $W$ is the Fateev--Zamolodchikov realization
\cite{FZ} at zero background charge. In the notation of
\cite[\S3.1]{CTWunit}, take $\alpha_0=0$, $b=1/\sqrt2$ and
interchange the two currents. The double contraction with $T$ is
proportional to the Laplacian of $\Phi$, so $W$ is primary.
Reversing the order of the factors and changing the signs of their
indices preserves Wick order. Since the coefficients are real,
$W_n^\dagger=W_{-n}$ and $(F_n^a)^\dagger=F_{-n}^a$.
The state $W_{-3}\Omega=\Phi(J_{-1})\Omega$ has squared norm
$(6+9\cdot 2)/36=2/3$.

The cyclic space generated from $\Omega$ by the $L_n,W_n$ realizes
the simple vacuum module. Indeed a proper submodule is graded by
$L_0$ and has no vacuum component. Moving adjoints of generating
modes across the inner product makes it orthogonal to the cyclic
space, so it is zero. This identifies the representation by uniqueness of the
irreducible vacuum quotient \cite[\S2.5 of the preprint]{CTWunit}.
One may also see uniqueness directly. In a vacuum matrix element
of a word in the $L_n,W_n$, commute the first negative mode to
the far left. The reordered word has zero expectation by
adjunction. Assign degree two to $L$ and three to $W$. Every
commutator lowers the total degree by the Virasoro relations,
primarity and \eqref{eq:WW} below. The
normal products give finite sums on the remaining vector.
A nonempty word of nonnegative modes kills $\Omega$. Induction
therefore fixes all inner products of descendants.

At energy $E$ consider the vectors
\[
 L_{-3}^{\,p}L_{-2}^{\,q}\Omega,\qquad
       p,q\ge0,\quad 3p+2q=E .
\]
In the polynomial Fock space their highest degrees in the creation
operators are the distinct integers $2(p+q)$. The term of highest
degree is a product of the nonzero quadratic creation parts of
$L_{-3}$ and $L_{-2}$. It is nonzero since the polynomial ring is
an integral domain. Thus these vectors are independent. The admissible $p$
are the integers in $[0,E/3]$ of the same parity as $E$. There are
$E/6+O(1)$ of them, so $\dim\HH[E]\to\infty$ as $E\to\infty$.

\subsection{The commutator}
For $v=z-w$ the contractions in $W(z)W(w)$ give
\[
 \frac{2}{3v^6}
 +\frac{\wick{J(z)\cdot J(w)}}{v^4}
 +\frac{\wick{F(z)\cdot F(w)}}{v^2}.
\]
These terms follow by contracting equal current coordinates with
$v^{-2}$, or equivalently by pairing the derivatives of order
$j=1,2,3$ of $\Phi$ with coefficient $1/(j!v^{2j})$.
The uncontracted and singly contracted
terms in $T(z)T(w)$ give
\[
 \ord{TT}=\tfrac14\wick{(J\cdot J)^2}+U,\qquad
 U=\tfrac12\wick{\partial^2J\cdot J}.
\]
Using $\sum_a(\partial_a\Phi(x))^2=(x\cdot x)^2/4$, Taylor
expansion of the contractions in $W(z)W(w)$ gives
\begin{equation}\label{eq:WW}
 W(z)W(w)\ \sim\
 \frac{2}{3v^6}+\frac{2T}{v^4}+\frac{\partial T}{v^3}
 +\frac{\ord{TT}}{v^2}
 +\frac{\frac12\partial\ord{TT}-\frac1{12}\partial^3T}{v} ,
\end{equation}
where all coefficients are evaluated at $w$. For the simple pole
one uses
$\frac16\wick{\partial^3J\cdot J}=\frac12\partial U-\frac1{12}\partial^3T$.
In \eqref{eq:normal} for $\ord{TT}$, reordering $L_1L_{-1}$ adds
$2L_0$, so
\begin{equation}\label{eq:TT}
 (\ord{TT})_0=\DD+2L_0 .
\end{equation}
Applying \eqref{eq:residues} with $m=3,n=-3$ gives
\[
 [W_3,W_{-3}]=\tfrac23 I+3(\ord{TT})_0+2L_0
             =3\DD+8L_0+\tfrac23 I .
\]
This proves \eqref{eq:comm}.\footnote{In terms of
$\Lambda=\ord{TT}-\tfrac3{10}\partial^2T$, the linear term alongside
$3\Lambda_0$ is $(37/5)L_0$. This agrees with
\cite[(3.10)--(3.11)]{BS} and the field relation
\cite[(4)]{CTWunit}. In the mode formulas (5) of
\arxiv{1910.08334v2} and (11) of \arxiv{2103.16475v5}, the factor of
$(m-n)(2m^2-mn+2n^2-8)L_{m+n}$ should be $1/30$ in place of the
printed $1/20$.}

\subsection{The ambient representation}
Even when $u$ belongs to the vacuum module, $J_m^a u$ need not.
We work in the lattice vertex operator algebra $\VV=V_{A_2}$ with
energy spaces $\VV[E]$. It is stable under the currents and has a
compact symmetry group fixing $W$. We recall the required facts
from the Frenkel--Kac construction \cite{FK}. For the unitary
structure see \cite[Theorem~4.12]{DL}.

The space $\VV$ is the orthogonal sum of the two-current Fock spaces
with momenta in the root lattice $A_2$. A momentum $\lambda$ has
ground energy $|\lambda|^2/2$ and $J_0$ acts there by $\lambda$.
In particular, the levels are nonnegative integers with finite
multiplicities. The two Cartan currents and the six root fields
$X^\alpha$ are the eight currents of the level-one affine
$\mathfrak{sl}_3$ algebra. We take the roots to be the rotations of
$(0,\sqrt2)$ by multiples of $\pi/3$. For each pair choose phases so
that $(X^\alpha_n)^\dagger=X^{-\alpha}_{-n}$, and write
$e^\alpha=X^\alpha_{-1}\Omega$ with norm one. The lattice vertex
formula \cite[\S2.3]{JP} gives
\begin{align}
 [J_m^a,X^\alpha(z)]&=\alpha_a z^m X^\alpha(z), \nonumber\\
 X^\alpha(z)e^{-\alpha}
 &=z^{-2}\exp\left(\sum_{r\ge1}\frac{\alpha\cdot J_{-r}}{r}z^r\right)
       \Omega .                                                   \label{eq:lattice}
\end{align}
The leading coefficient has sign fixed by
$\ip{\Omega}{X^\alpha_1 e^{-\alpha}}=1$.
An orthonormal basis of Hermitian currents consists of the Cartan
currents and, for each
opposite pair, $(X^\alpha+X^{-\alpha})/\sqrt2$ and
$(X^\alpha-X^{-\alpha})/(\ii\sqrt2)$. Their zero modes multiplied
by $\ii$ integrate on each level to a unitary action of $\SU(3)$.
The currents are primary of weight one, so their zero modes
commute with all Virasoro modes. The eight currents transform in
the adjoint representation.

Write $Y(v,z)$ for the field of a state $v$. We use the standard
state--field identities, with $I$ a current and $r\ge0$,
\[
 [I_0,Y(v,z)]=Y(I_0v,z),\qquad
 Y(X_{-h_X-r}v,z)=\tfrac1{r!}\ord{(\partial^r X)Y(v,z)} .
\]
The first follows from \eqref{eq:residues}, since the simple pole
has state $I_0v$. The second expresses the regular coefficient of
degree $r$ in the field product.

The $\SU(3)$ action fixes $W$. The Cartan zero modes kill its state, and
$X^\alpha_0$ applied to that state gives the coefficient of $z^{-1}$ in
\[
 \Phi(J_{-1}-\alpha/z)
 \exp\left(\sum_{r\ge1}\frac{\alpha\cdot J_{-r}}{r}z^r\right)e^\alpha .
\]
In polar coordinates $\Phi=\rho^3\cos(3\theta)/6$, so it is
invariant under the reflections in the lines perpendicular to
the roots. It is even and at most quadratic in the coordinate
along $\alpha$.
Writing $\partial_\alpha$ for the directional derivative and using
$|\alpha|^2=2$, we get
\[
 \partial_\alpha^3\Phi=0,\qquad
 \partial_\alpha\Phi(x)=\tfrac12(\alpha\cdot x)
                              \partial_\alpha^2\Phi(x).
\]
The coefficient vanishes by these two identities. The derivation
property now implies that every $W_n$ commutes with $\SU(3)$.

\subsection{Averaging a current moment}
For a unit vector $u\in\VV[E]$ write $D=D(u)$ and set
\[
 e_m=\sum_a\norm{J_m^a u}^2,\qquad
 S_j=\sum_{m>0}m^j e_m \quad (j=1,2,3).
\]
For scalar functions $X$ on the level we write
$\overline X(u)=\int_{\SU(3)}X(gu)\,\dd g$, with normalized Haar
measure. This average leaves $D$ and $\norm{W_nu}^2$ unchanged.

\begin{lemma}\label{lem:haar}
For every such $u$,
\begin{equation}\label{eq:haar}
 \overline{S_2}=\frac{3D-E}{8}.
\end{equation}
In particular $D\le(8E^3+E)/3$.
\end{lemma}

\begin{proof}
Take a Hermitian orthonormal basis $I^b$, $1\le b\le8$, of currents
starting with $J^1,J^2$. In the invariant quadratic contraction one
may pair $X^\alpha$ with $X^{-\alpha}$ and sum over the six roots.
The two Casimir states needed here are
\begin{align}
 \sum_b I^b_{-1}I^b_{-1}\Omega&=8L_{-2}\Omega,                    \label{eq:cas2}\\
 \sum_b I^b_{-3}I^b_{-1}\Omega
 &=\left(3J_{-3}\cdot J_{-1}+\tfrac34J_{-2}\cdot J_{-2}
                +\tfrac38(J_{-1}\cdot J_{-1})^2\right)\Omega
                                                                  \nonumber\\
 &=\tfrac32(L_{-2}^2+L_{-4})\Omega .                            \label{eq:cas4}
\end{align}
For general Casimir identities see \cite[Lemma~2.5]{MMS}.
Here they follow directly from the coefficients of $z^2,z^4$ in the
exponential in \eqref{eq:lattice}. Indeed,
$\sum_\alpha \alpha\alpha^{\mathsf T}=6I$ and
$\sum_\alpha(\alpha\cdot x)^4=9(x\cdot x)^2$, while the odd powers
cancel. In the final equality use $[L_{-2},J_{-1}^a]=J_{-3}^a$.

For a Hermitian current $X$, the field of $X_{-3}X_{-1}\Omega$ is
$\frac12\ord{\partial^2X\,X}$. Combining the indices $n,-n$
in \eqref{eq:normal} gives its zero mode
$\sum_{n>0}(n^2+2)X_{-n}X_n+X_0^2$.
Thus the unweighted part of the zero mode on the left of
\eqref{eq:cas4} is $8L_0$ by \eqref{eq:cas2}. The field of
$L_{-4}\Omega$ is $\frac12\partial^2T$, with zero mode $3L_0$.
It follows that
\[
 \sum_{b=1}^8\sum_{n>0} n^2 I^b_{-n}I^b_n+8L_0
              =\tfrac32(\DD+2L_0+3L_0).
\]
Hence the weighted sum over the eight currents is
$(3\DD-L_0)/2$. The group average of the orthogonal projection
onto the Cartan plane is $(2/8)I$, by irreducibility of the
adjoint representation and trace. Taking this fraction of the
weighted sum and evaluating on $u$ proves \eqref{eq:haar}. By \eqref{eq:sugawara}, $\sum_{m>0}e_m\le E$.
Since $J_m^a u=0$ for $m>E$, we have $S_2\le E^3$.
\end{proof}

\section{The strict comparison of modes}\label{sec:comparison}

We prove Proposition~\ref{prop:mode} on $\VV$. Our aim is to estimate
$\norm{W_3u}^2$ in units of $ED(u)$. Commuting a current through $W_3$
produces a quadratic field. In order to retain its contribution with
the correct sign, we shall also commute $W_3$ with the oscillator
number
\[
 \mathsf N=\sum_{m>0}m^{-1}J_{-m}\cdot J_m .
\]
All forms in this section are evaluated on a unit vector $u\in\VV[E]$.
In sums over nonnegative indices a prime gives weight $1/2$ to
index zero. In particular, $\sumpt_{m\ge0} e_m=E$. Write
$\av_q$ for the arithmetic mean over $q=3,-3$.

\subsection{Two estimates on a level}
Put $f_n=\sum_a\norm{F_n^a u}^2$ and define
\begin{align}
 w&=\av_q\norm{W_q u}^2,\qquad
 G=-\av_q\re\ip{W_q u}{[\mathsf N,W_q]u},                         \label{eq:wG}\\
 Y&=\tfrac12\sump_{m\ge0}\sum_a D(J_m^a u)
                       +\sum_{m>0}m f_{m+3}.                       \label{eq:Y}
\end{align}
Here $w$ is group invariant and $Y$ is nonnegative.
The first term of $Y$ measures $D$ on the vectors obtained by
applying a current. The second comes from $[J_m^a,W_3]=mF^a_{m+3}$.
Let
\[
 \kappa=\limsup_{E\to\infty}
 \ \sup_{\substack{u\in\VV[E]\\ \norm{u}=1}}
              \frac{\norm{W_3u}^2}{ED(u)} .
\]
The factor $1/2$ in $Y$ comes from the threshold in
Lemma~\ref{lem:recurrence}. We will show that along any sequence
attaining this limsup,
$\liminf\overline Y/(ED)\ge\min\{\kappa,1/2\}$. The following two
inequalities then force $\kappa<1/2$.

\begin{proposition}\label{prop:bounds}
For $E\ge 3$ the forms in \eqref{eq:wG}--\eqref{eq:Y} satisfy
\begin{align}
 \overline G&\ge
 3w-\sqrt{2w(E+3)(D+\overline{S_2}+18E+6)},                      \label{eq:lower}\\
 \overline G+\overline Y&\le \tfrac{79}{96}ED .                  \label{eq:upper}
\end{align}
\end{proposition}

We first show how these inequalities imply the strict comparison.
The proof of \eqref{eq:lower} is given at the end of this section.
Section~\ref{sec:cancellation} proves \eqref{eq:upper} by expanding
$G$ as a double commutator.

\begin{proof}[Deduction of Proposition~\ref{prop:mode}]
By \eqref{eq:comm},
$w=\norm{W_3u}^2+(3D+8E+2/3)/2$.
Put $x=w/(ED)$ and $y=\overline Y/(ED)$. Since $D\ge E^2$,
\eqref{eq:haar} and Proposition~\ref{prop:bounds} give
\begin{equation}\label{eq:scalar}
 3x-\sqrt{(11/4+O(E^{-1}))x}+y\le \tfrac{79}{96}
\end{equation}
uniformly on unit vectors. In particular $y\ge0$ implies that $x$
is bounded, so $\kappa<\infty$. Choose a sequence of levels and
unit vectors on which the ratio defining $\kappa$ tends to $\kappa$.
Then $x\to\kappa$ on this sequence.

To obtain a lower bound for $y$, apply \eqref{eq:sugawara} to
$W_3u$. A single contraction in \eqref{eq:poly} gives
$[J_m^a,W_q]=mF^a_{m+q}$. Consequently
\[
 (E-3)\norm{W_3u}^2
  =\sump_{m\ge0}\sum_a
          \norm{W_3J_m^a u+mF^a_{m+3}u}^2 .
\]
For $0\le m<E$ use
$\norm{\xi+m\zeta}^2\le E\norm{\xi}^2/(E-m)+Em\norm{\zeta}^2$.
For $m\ge E$, both $W_3J_m^a u$ and $F^a_{m+3}u$ vanish
by their energy shifts. Thus
\begin{equation}\label{eq:transport}
 (1-3/E)\norm{W_3u}^2
 \le \sump_{0\le m<E}\sum_a\frac{\norm{W_3 J_m^a u}^2}{E-m}
       +\sum_{m>0}m f_{m+3}.
\end{equation}
For any $\epsilon>0$, all vectors $\xi\in\VV[e]$ with $e>0$ satisfy
\[
 \frac{\norm{W_3\xi}^2}{e}
   \le (\kappa+\epsilon)D(\xi)+C_\epsilon\norm{\xi}^2 .
\]
Indeed, the first term suffices for large $e$, and the remaining
levels are finite dimensional. Since $\kappa$ was defined on $\VV$,
this bound applies to every $J_m^a u$ in \eqref{eq:transport},
including $m=0$. Apply it and use
$\sumpt_{m\ge0}e_m=E$. Averaging over the group gives
\[
 (1-3/E)\frac{\norm{W_3u}^2}{ED}
 \le \max\{2(\kappa+\epsilon),1\}\,y+\frac{C_\epsilon}{D}.
\]
On the chosen sequence, first take the lower limit and then let
$\epsilon$ decrease to zero. We find $\liminf y\ge\min\{\kappa,1/2\}$.
Thus \eqref{eq:scalar} implies
\begin{equation}\label{eq:threshold}
 3\kappa-\sqrt{11\kappa/4}+\min\{\kappa,1/2\}\le \tfrac{79}{96}.
\end{equation}
The left side of \eqref{eq:threshold} is increasing on $[1/2,\infty)$ and its value at $1/2$
is $2-\sqrt{11/8}>79/96$, since $113^2-96^2(11/8)=97>0$.
Hence $\kappa<1/2$.
In fact, solving the remaining quadratic in $\sqrt\kappa$ gives
$\kappa\le(112+\sqrt{6303})/384$. Any $\beta$ strictly between
$\kappa$ and $1/2$ now gives \eqref{eq:mode} above some level.
\end{proof}

\subsection{The lower bound}
We need two identities for the fields $F^1,F^2$ of \eqref{eq:poly}.
\begin{lemma}\label{lem:F}
One has
\begin{equation}\label{eq:F}
 f_0+2\sum_{n>0}f_n=D+S_2,\qquad
 f_{-n}-f_n=4nE+(n^3-n)/3\quad(n>0).
\end{equation}
\end{lemma}

\begin{proof}
For each $a$, the singular part of $F^a(z)F^a(w)$ is
$v^{-4}+2T/v^2+\partial T/v$, where $v=z-w$. This gives the second
identity. The uncontracted terms in the sum of the two regular
coefficients give $\wick{(J\cdot J)^2}/4$. The single contractions
give $2U$. Hence
\[
 \sum_a\ord{F^aF^a}=\ord{TT}+U .
\]
The zero mode of $U$ has expectation $S_2+2E$. On the left the two
terms $F_1^a F_{-1}^a$ each add $2E$ when reordered, so the expectation
is $f_0+2\sum_{n>0}f_n+4E$. The first identity follows from
\eqref{eq:TT}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:lower}]
The oscillator number counts each creation operator once. Thus
\begin{equation}\label{eq:creator}
 \tfrac12(3W_q+[\mathsf N,W_q])
       =\sump_{m\ge0}\sum_a J_{-m}^a F^a_{m+q}.
\end{equation}
Indeed, for a Wick monomial containing $n_-$ negative, $n_+$ positive
and $n_0$ zero indices, the coefficient on the left is multiplied by
$(3+n_--n_+)/2=n_-+n_0/2$. Differentiating $\Phi$ selects each factor
with its multiplicity, as required on the right.

Pair the right side with a unit vector at energy $E-q$. By
Cauchy--Schwarz and \eqref{eq:sugawara} its squared norm on $u$
is at most $(E-q)\sumpt_{m\ge0} f_{m+q}$. The exact mean of the
shifted sums is
\begin{align*}
 \av_q\sump_{m\ge0} f_{m+q}
 &=\tfrac12 f_0+\sum_{n>0}f_n
 +\tfrac12\sum_{n=1}^2(f_{-n}-f_n)+\tfrac14(f_{-3}-f_3)\\
 &=\tfrac12(D+S_2)+9E+3
\end{align*}
by Lemma~\ref{lem:F}. Take the real inner product of
\eqref{eq:creator} applied to $u$ with $W_q u$ and average over
both signs and the group. Using $E-q\le E+3$, Cauchy--Schwarz
in these averages gives
\[
 \frac{3w-\overline G}{2}
 \le \sqrt{w(E+3)\bigl(\tfrac12(D+\overline{S_2})+9E+3\bigr)} .
\]
This is \eqref{eq:lower}.
\end{proof}

\section{Cancellation in the upper bound}\label{sec:cancellation}

We keep the notation and the unit vector $u\in\VV[E]$ of
Section~\ref{sec:comparison}. In the expansion of $G+Y$ the
weighted sums involving $F^a$ will reduce to an unweighted sum.
The remaining mixed terms couple a current to a Virasoro mode.
For $i\ge0$ and $r>0$ put
\[
 b_{ir}=\re\sum_a\ip{J_{i+r}^a u}{J_i^a L_r u},\qquad
 H=\sum_{r>0}r\norm{L_r u}^2 ,
\]
and form the two sums
\[
 K=\sump_{i\ge0}\sum_{r>0}(i+r)b_{ir},\qquad
 M=\sump_{i\ge0}\sum_{r>0}r b_{ir}.
\]
The half weight at $i=0$ ensures that $2K$ includes the full
momentum contribution $\sum_{r>0}r b_{0r}$, whereas $K-M$
contains none of it.

\begin{lemma}\label{lem:exact}
With $Q=2K+2M-3H-\frac76 S_3$ one has
\begin{equation}\label{eq:exact}
 G+Y=\tfrac12 ED+Q+(E+\tfrac{25}6)S_1
                    -\tfrac32(D+S_2)-8E-1 .
\end{equation}
\end{lemma}

\begin{proof}
Write
\[
 \mathcal T=\sump_{m\ge0}\sum_a D(J_m^a u),\qquad
 Z_\pm=\sum_{p>0}p f_{p\pm3},
 \qquad Y=\tfrac12\mathcal T+Z_+ .
\]
\smallskip
\noindent\emph{The current sum.}
The $L_0^2$ part of $\mathcal T$ is
$E^3-2ES_1+S_2$. In the rest, use
$L_r J_m^a=J_m^a L_r-mJ_{m+r}^a$. The squares of the first terms
give $2\sum_{r>0}(E-r)\norm{L_r u}^2$ by \eqref{eq:sugawara}.
The cross terms give $-4(K-M)$, and the remaining squares give
$2\sum_{p>0}e_p\sum_{m=1}^{p-1}m^2$. Thus
\begin{equation}\label{eq:T}
 \mathcal T=ED-2E S_1-2H-4K+4M+\tfrac23 S_3+\tfrac13 S_1 .
\end{equation}

\smallskip
\noindent\emph{The double commutator.}
To expand $G$, use $[\mathsf N,W_q]^\dagger=-[\mathsf N,W_{-q}]$ to write
\begin{align}
 G&=\tfrac12\av_q\ip{u}{[[\mathsf N,W_q],W_{-q}]u} \nonumber\\
  &=\av_q\sum_{p>0,a}\re\ip{J_p^a u}{[F_{p+q}^a,W_{-q}]u}
                   -\tfrac12(Z_++Z_-).                           \label{eq:double}
\end{align}
Indeed, commuting $J_{-p}^a J_p^a/p$ with $W_q$ gives
$-F_{q-p}^a J_p^a+J_{-p}^a F_{p+q}^a$. Commuting the $F$ factors
with $W_{-q}$ gives two adjoint contributions after averaging.
Commuting the $J$ factors gives the negative squares with indices
$p-q$ and $p+q$.

For modes, $\wick{J_s^a L_t}$ denotes $J_s^a L_t$ for $s<0$ and
$L_tJ_s^a$ for $s\ge0$, giving Wick order in all three currents.
The remaining commutator is
\begin{equation}\label{eq:FW}
 [F_n^a,W_q]=\sum_{s\in\ZZ}(2s-q)\wick{J_s^a L_{n+q-s}}
                    +\tfrac{n^3-n}{6}J_{n+q}^a .
\end{equation}
In $F^a(z)W(w)$ the double contractions give $J^a(w)/v^4$, with
$v=z-w$. The single contractions give
\[
 \frac{\wick{J^a(w)(J(z)\cdot J(w))-J^a(z)T(w)}}{v^2}
 \ \sim\
 \frac{\wick{J^aT}}{v^2}
 +\frac{\wick{J^a\partial T-(\partial J^a)T}}{v}.
\]
Indeed, the third derivatives $d_{abc}$ of $\Phi$ satisfy
$\sum_c d_{abc}d_{cij}=\delta_{ai}\delta_{bj}+
 \delta_{aj}\delta_{bi}-\delta_{ab}\delta_{ij}$.
Taking residues gives $\binom{n+1}3$ for the linear term and
$(n+1)-(n+q-s+2)+(s+1)=2s-q$ for the cubic one.

In \eqref{eq:double} the linear term of \eqref{eq:FW} contributes
$(S_3+26S_1)/6$ after averaging. The cubic term gives $2B$, where
\[
 B=\sum_{p>0,\,s\in\ZZ,\,a}s\re\ip{J_p^a u}{\wick{J_s^a L_{p-s}}u}.
\]
We detail the reordering, since the coefficient of $S_3$ will be
used exactly. The diagonal $s=p$ gives $ES_1-S_2$.
For $p>s>0$, pair $(p,s)$ with $(s,p)$. Taking the adjoint in the
second term and using $L_{p-s}J_s^a=J_s^a L_{p-s}-sJ_p^a$, we get
\[
 (p+s)b_{s,p-s}-s(p+s)e_p,\qquad
 \sum_{s=1}^{p-1}s(p+s)=\tfrac16(5p^3-6p^2+p).
\]
For $s<0$ put $r=p-s$ and symmetrize in $p,-s$.
This part of $B$ is
\[
 -\sum_{r>0}r\re\ip{\tfrac12\sum_{j=1}^{r-1}J_j\cdot J_{r-j}u}{L_ru}
      =-H+\sum_{r>0}\sum_{i\ge0}r b_{ir},
\]
since $L_r=\tfrac12\sum_{j=1}^{r-1}J_j\cdot J_{r-j}
              +\sum_{i\ge0}J_{-i}\cdot J_{i+r}$.
Here the $i=0$ term has full weight. Together with the positive
pairs this gives coefficient $2(i+r)$ for $i>0$ and $r$ for $i=0$.
Consequently
\[
 B=2K-H+ES_1-\tfrac56 S_3-\tfrac16 S_1 ,
\]
and \eqref{eq:double} becomes
\begin{equation}\label{eq:G}
 G=4K-2H-\tfrac32 S_3+(2E+4)S_1-\tfrac12(Z_++Z_-).
\end{equation}

\smallskip
\noindent\emph{The shifted sums.}
Adding $Y$ to \eqref{eq:G} leaves the term $-\tfrac12(Z_--Z_+)$.
In $\tfrac12(Z_--Z_+)$ each $f_n$ with $n\ge3$ has coefficient
three. Separating the remaining indices and using \eqref{eq:F}
gives
\begin{align*}
 \tfrac12(Z_--Z_+)
 &=\tfrac32\left(f_0+2\sum_{n>0}f_n\right)
          +(f_{-1}-f_1)+\tfrac12(f_{-2}-f_2)\\
 &=\tfrac32(D+S_2)+8E+1 .
\end{align*}
Together with \eqref{eq:T} this proves \eqref{eq:exact}.
\end{proof}

\begin{lemma}\label{lem:squares}
The mixed terms in Lemma~\ref{lem:exact} satisfy
\begin{equation}\label{eq:Q}
 Q\le\tfrac16(ED-E^3)+\tfrac5{12}ES_2-S_2 .
\end{equation}
\end{lemma}

\begin{proof}
We split $2K+2M$ into $2K-\frac43 M$ and $\frac{10}3 M$.
The two squares below are chosen so that the resulting coefficients
of $H$ and $S_3$ cancel those in $Q$.

First expand the nonnegative expression
\[
 \tfrac13\sump_{i\ge0}\sum_{r>0,a}
       \norm{J_i^a L_r u-(3i+r)J_{i+r}^a u}^2 .
\]
Its cross term is $-2K+\frac43 M$. By \eqref{eq:sugawara},
\[
 \sump_{i\ge0}\sum_{r>0,a}\norm{J_i^a L_r u}^2
   =\sum_{r>0}(E-r)\norm{L_ru}^2=\tfrac12(ED-E^3)-H.
\]
For $p=i+r$ the other coefficient before multiplication by $1/3$ is
\[
 \sum_{r=1}^{p-1}(3p-2r)^2+\tfrac12 p^2
     =\tfrac{13}3p^3-\tfrac92p^2+\tfrac23p
     \le\tfrac{13}3p^3-3p^2 .
\]
It follows that
\begin{equation}\label{eq:square1}
 2K-\tfrac43 M
  \le\tfrac16(ED-E^3)-\tfrac13 H+\tfrac{13}9 S_3-S_2 .
\end{equation}

For the second square, use half weight at zero and put
$V_r=\sumpt_{i\ge0} J_{-i}\cdot J_{i+r}u$.
Testing on unit vectors of energy $E-r$ as in the proof of
\eqref{eq:lower} gives
$\norm{V_r}^2\le(E-r)\sumpt_{i\ge0}e_{i+r}$ for $1\le r\le E$,
and $V_r=0$ for $r>E$. Hence
\begin{align*}
 \sum_{r>0}r\norm{V_r}^2
 &\le\sum_{p>0}\left(\sum_{r=1}^{p-1}r(E-r)+\tfrac12 p(E-p)\right)e_p\\
 &=\tfrac12 ES_2-\tfrac13 S_3-\tfrac16 S_1 .
\end{align*}
Since $\sum_{r>0}r\re\ip{V_r}{L_r u}=M$, the nonnegativity of
$\tfrac56\sum_{r>0}r\norm{V_r-2L_r u}^2$ gives
\begin{equation}\label{eq:square2}
 \tfrac{10}3 M\le\tfrac{10}3 H+\tfrac5{12}ES_2-\tfrac5{18}S_3 .
\end{equation}
Adding \eqref{eq:square1} and \eqref{eq:square2} proves \eqref{eq:Q}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:upper}]
By Cauchy--Schwarz,
\[
 ES_1\le\sqrt{E^3 S_2}\le\tfrac16 E^3+\tfrac32 S_2 .
\]
Apply Lemma~\ref{lem:squares} in \eqref{eq:exact} and use this
bound and $S_1\le S_2$ to get
\[
 G+Y\le\tfrac23 ED+\tfrac5{12}ES_2
               +\tfrac{19}6 S_2-\tfrac32D-8E-1 .
\]
Upon averaging, $\overline{S_2}\le3D/8$ by Lemma~\ref{lem:haar}.
Since $\frac23+\frac5{12}\cdot\frac38=\frac{79}{96}$, we get
\[
 \overline G+\overline Y\le
 \tfrac{79}{96}ED-\tfrac5{16}D-8E-1 .
\]
This proves \eqref{eq:upper} and completes Proposition~\ref{prop:bounds}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:indices}]
Proposition~\ref{prop:mode} now follows from
Section~\ref{sec:comparison}. By Lemma~\ref{lem:recurrence} and
the unbounded multiplicities proved in Section~\ref{sec:currents},
the restriction of $A$ to each space in \eqref{eq:blocks} has
two infinite deficiency indices. So does their direct sum $A$.

It remains to compare the domains. By Proposition~\ref{prop:mode},
\eqref{eq:comm} and the upper bound on $D$ in Lemma~\ref{lem:haar},
both modes have norm at most $C(1+E)^2$ on $\HH[E]$.
A fixed mode shifts distinct levels to distinct levels, so
\[
 \norm{W_{\pm3}\xi}\le C\norm{(1+L_0)^2\xi}
 \qquad(\xi\in\HH_{\mathrm{fin}}).
\]
Thus $W_{\pm3}\xi=\lim_{N\to\infty}W_{\pm3}P_N\xi$ exists for
$\xi\in\dom L_0^2$, in particular for $\xi\in\HH_\infty$. For such
smooth $\xi$, the finite-energy vectors $P_N\xi$ converge to $\xi$
in the graph norm of the mode sum on $\HH_\infty$. This proves
equality of the closures.
\end{proof}

\subsection*{Other single harmonics}
For each fixed positive frequency the limiting inequality
\eqref{eq:threshold} is unchanged.

\begin{corollary}\label{cor:frequencies}
For each integer $h\ge1$ and real $\phi$, the operator
$W(\cos(h\theta+\phi))$ has deficiency indices $(\infty,\infty)$
on both domains of Theorem~\ref{thm:indices}. The closures agree.
\end{corollary}

\begin{proof}
With our Fourier convention,
\[
 W(\cos(h\theta+\phi))
   =\tfrac12(e^{\ii\phi}W_h+e^{-\ii\phi}W_{-h}).
\]
Conjugating the operator for $\phi=0$ by $e^{-\ii\phi L_0/h}$
gives this sum and preserves both domains. Take $\phi=0$.
With $a_h=(h^3-h)/3$ and $c_h=\binom{h+2}5$,
\eqref{eq:residues}, \eqref{eq:WW} and \eqref{eq:TT} give
\begin{equation}\label{eq:hcomm}
 [W_h,W_{-h}]=h\DD+a_hL_0+\tfrac23 c_h I .
\end{equation}
Indeed the coefficient of $L_0$ after substituting \eqref{eq:TT} is
$2\binom{h+2}3-2\binom{h+2}2+2+2h=a_h$.

Fix $h$ and a unit vector $u\in\VV[E]$ with $E\ge h$.
Use $q=\pm h$ in $w,G$. Set $Z_\pm=\sum_{p>0}p f_{p\pm h}$ and
$Y=\tfrac12\mathcal T+Z_+$, retaining the half weight at zero in
$\mathcal T$. Let $\kappa_h$ denote the limsup in
Section~\ref{sec:comparison} with $W_h$ in place of $W_3$.
For $\Delta_n=f_{-n}-f_n$, reindexing gives
\begin{align*}
 \av_q\sump_{m\ge0}f_{m+q}
   &=\tfrac12(D+S_2)+\tfrac12\sum_{n=1}^{h-1}\Delta_n
                          +\tfrac14\Delta_h,\\
 \tfrac12(Z_--Z_+)
   &=\tfrac h2(D+S_2)+\tfrac12\sum_{n=1}^{h-1}(h-n)\Delta_n .
\end{align*}
By \eqref{eq:F}, the corrections to the first terms on the right
are $h^2E+h^2(h^2-1)/24$ and $a_hE+c_h$, respectively.
In \eqref{eq:double} the cubic part of \eqref{eq:FW} still gives
$2B$, and the linear part now gives
$(S_3+(3h^2-1)S_1)/6$. Thus \eqref{eq:T} yields
\[
 G+Y=\tfrac12 ED+Q+
       \left(E+\tfrac{3h^2-2}6\right)S_1-\tfrac12(Z_--Z_+).
\]
Apply \eqref{eq:Q}, $ES_1\le E^3/6+3S_2/2$ and $S_1\le S_2$ as
before. The coefficient of $S_2$ apart from the term $5ES_2/12$
is then $(3h^2-3h+1)/6>0$. Using $\overline{S_2}\le3D/8$ gives
\[
 \overline G+\overline Y\le
   \tfrac{79}{96}ED+\tfrac{3h^2-11h+1}{16}D-a_hE-c_h .
\]

The creator count \eqref{eq:creator} is unchanged. With $E+h$ in
place of $E+3$, the first reindexing above and $D\ge E^2$ therefore
give, for $x=w/(ED)$ and $y=\overline Y/(ED)$,
\[
 3x-\sqrt{(11/4+O_h(E^{-1}))x}+y
             \le\tfrac{79}{96}+O_h(E^{-1}) .
\]
All errors are uniform on unit vectors for fixed $h$.
By \eqref{eq:hcomm}, $x-\norm{W_hu}^2/(ED)=O_h(E^{-1})$.
Replacing $W_3$ by $W_h$ in \eqref{eq:transport} changes the
factor on the left to $1-h/E$ and the shift on the right to $h$.
Thus $\liminf y\ge\min\{\kappa_h,1/2\}$ along a maximizing
sequence, giving \eqref{eq:threshold} for $\kappa_h$ and hence
$\kappa_h<1/2$.

Use the blocks of energies $hk+j$ for $0\le j<h$.
For $h=1,2$ both modes annihilate $\Omega$. In these cases split
off the reducing vacuum line and leave its block zero.
Then \eqref{eq:hcomm} gives $C_k>0$ on each nonzero block and
$C_k\ge h^3 k^2 I$. For $\kappa_h<\beta<b<1/2$ we have
$R_k\le\beta(k+j/h)C_k\le bk C_k$ eventually. The dimensions
tend to infinity in every class by the argument of
Section~\ref{sec:currents}. Lemma~\ref{lem:recurrence} and the graph
norm argument for Theorem~\ref{thm:indices} finish the proof.
\end{proof}

\section{Limits of the finite sections}\label{sec:limits}

We return to $A=(W_3+W_{-3})/2$ and prove Theorem~\ref{thm:limits}.
In the class of energies $3k+j$, the last retained block has index
$\lfloor(N-j)/3\rfloor$. Its parity determines which of two
extensions the finite sections approach in that class. As $N$
increases, the three parities cycle through six patterns.
We identify the extensions by computing their Cayley transforms.

\subsection{A grading adapted to the cutoff}
Set $S=\overline A$. For each integer $N\ge0$ define the
self-adjoint unitary $\Gamma_N$ by
\begin{equation}\label{eq:grading}
 \Gamma_N|_{\HH[E]}=(-1)^{\lfloor(N-E)/3\rfloor} I .
\end{equation}
Thus $\Gamma_N$ is the identity for $N-3<E\le N$ and
$\Gamma_{N+3}=-\Gamma_N$. Since $A$ shifts energy by $\pm3$,
$\Gamma_N$ anticommutes with $A$ and with every finite section.
It preserves the algebraic domain, so it also anticommutes with
$S$ and $S^*$.

For a fixed $y>0$ set
\[
 \NN_{\pm y}=\ker(S^*\mp\ii y I),\qquad
 V=(S-\ii y I)(S+\ii y I)^{-1}.
\]
The ranges of $S\pm\ii y I$ are closed by
$\norm{(S\pm\ii y I)x}^2=\norm{Sx}^2+y^2\norm{x}^2$ and closedness
of $S$. Thus $V$ is an isometry from $\NN_y^\perp$ onto
$\NN_{-y}^\perp$, and $\Gamma_N\NN_y=\NN_{-y}$.

For $N\ge3$ put
\[
 \mathcal R_N=(A+\ii y I)P_{N-3}\HH,\qquad
 \mathcal F_N=P_N\HH\ominus\mathcal R_N .
\]
Write $P_X$ for the orthogonal projection onto a closed subspace $X$.
We claim that the Cayley transform
$U_N=(A_N-\ii y I)(A_N+\ii y I)^{-1}$ satisfies
\begin{equation}\label{eq:finiteCayley}
 U_N=V P_{\mathcal R_N}-\Gamma_N P_{\mathcal F_N}-(I-P_N).
\end{equation}
Indeed, $A_N$ and $A$ agree on $P_{N-3}\HH$, so $U_N=V$ on
$\mathcal R_N$. For $x\in\mathcal F_N$, orthogonality to
$\mathcal R_N$ means that $(A_N-\ii y I)x$ is supported on
$(P_N-P_{N-3})\HH$. Hence
\[
 (A_N+\ii y I)\Gamma_N x
   =-\Gamma_N(A_N-\ii y I)x=-(A_N-\ii y I)x .
\]
This gives $U_Nx=-\Gamma_Nx$ on $\mathcal F_N$. On
$(I-P_N)\HH$ the Cayley transform is $-I$.

\subsection{Six extensions}
The spaces $\mathcal R_N$ increase and their union is dense in
$\ran(S+\ii y I)=\NN_y^\perp$, since the finite-energy vectors
are a core for $S$. Thus $P_{\mathcal F_N}=P_N-P_{\mathcal R_N}$
converges strongly to $P_{\NN_y}$. By \eqref{eq:finiteCayley},
\begin{equation}\label{eq:Cayley}
 U_{6m+r}\ \longrightarrow\ U^{(r)}
   =V P_{\NN_y^\perp}-\Gamma_r P_{\NN_y}
 \quad\text{strongly},\qquad 0\le r\le5 .
\end{equation}
Each limit $U=U^{(r)}$ is unitary. For $x\in\dom S$,
\[
 (I-U)(S+\ii y I)x=2\ii y x,\qquad
 (I+U)(S+\ii y I)x=2Sx .
\]
In particular $I-U$ has dense range and $U$ has no nonzero fixed
vector. The inverse Cayley transform
$A^{(r)}=\ii y(I+U)(I-U)^{-1}$ on $\ran(I-U)$ extends $S$.
Unitarity gives symmetry, and adding or subtracting $\ii y I$
gives a surjection onto $\HH$, so $A^{(r)}$ is self-adjoint.
Since $(A_N+\ii y I)^{-1}=(I-U_N)/(2\ii y)$, the asserted
strong resolvent convergence follows. Uniqueness of the limit
shows that these extensions are independent of $y$.

All the spaces $\HH_j$ reduce $S$, $S^*$ and the finite sections.
At energy $3k+j$ the sign in \eqref{eq:grading} is $(-1)^k$
times a sign depending on $r$ and $j$. For $r=0,\dots,5$ the
triples of these signs, ordered by $j=0,1,2$, are respectively
\[
 (+,-,-),\quad (+,+,-),\quad (+,+,+),\quad
 (-,+,+),\quad (-,-,+),\quad (-,-,-).
\]
Since $\NN_y\cap\HH_j$ is infinite dimensional for every $j$,
\eqref{eq:Cayley} gives six distinct Cayley transforms.
No other limits occur, since every subsequence contains a further
subsequence with constant residue modulo six.
On $\HH_0$ there are just two limits, common to $r=0,1,2$ and to
$r=3,4,5$, respectively.

\subsection{Convergence of the unitary groups}
Fix a residue $r$ and take $N=6m+r$. The resolvents at both signs
converge strongly, since strong convergence of unitaries to a unitary
implies strong convergence of their adjoints. The two scalar resolvent
functions generate a dense subalgebra of $C_0(\RR)$ by
Stone--Weierstrass. The continuous functional calculi therefore
converge strongly for each function in $C_0(\RR)$, and uniformly
on compact subsets of $C_0(\RR)$ by contractivity and a finite net.

For $t$ in a compact interval the functions
$x\mapsto e^{-\ii tx}/(x+\ii y)$ form such a compact set, by norm
continuity in $t$. This gives uniform strong convergence of
$e^{-\ii t A_N}(A_N+\ii y I)^{-1}$ on that interval.
By unitarity, replacing the resolvent by its strong limit introduces
an error tending to zero on each fixed vector, uniformly in $t$.
This proves the assertion on the dense range of the limiting
resolvent, hence on all of $\HH$. After right multiplication by any
fixed finite-rank projection the convergence is in operator norm.

This explains why eventual agreement on finite-energy vectors
does not suffice here. For any self-adjoint perturbations $B_N$
supported on the top three levels and any $\xi\in\HH_{\mathrm{fin}}$,
\[
 (A_N+B_N+\ii y I)^{-1}(A+\ii y I)\xi=\xi
 \qquad\text{for all sufficiently large }N .
\]
The uniform resolvent bound extends this convergence to
$\NN_y^\perp$. Essential self-adjointness would make this space
all of $\HH$. Here \eqref{eq:Cayley} gives different limits on
$\NN_y$ already for $B_N=0$.

\subsection{Separation on the vacuum}
Since $\Omega\in\HH_0$, at most two vacuum return amplitudes can
arise. To distinguish them, apply Lemma~\ref{lem:recurrence} on
$\HH_0$ with $u_0(\ii y)=\Omega$ and $a=27$. Regard the solution $u(\ii y)$ as a vector of $\NN_y$
by taking zero components in the other two subspaces.
Since $\tau=\pi\sqrt2/9<1/2$, for all sufficiently large $y$ we have
\begin{equation}\label{eq:projection}
 \norm{P_{\NN_y}\Omega}^2
 \ge\frac{|\ip{u(\ii y)}{\Omega}|^2}{\norm{u(\ii y)}^2}
 \ge C^{-2}(1+y)^{-2M}e^{-2\tau y}>2e^{-y}.
\end{equation}
As $\Gamma_3=-\Gamma_0$ and $\Gamma_0\Omega=\Omega$,
equation \eqref{eq:Cayley} gives
\begin{equation}\label{eq:vacres}
 \ii y\ip{\Omega}{\big((A^{(0)}+\ii y I)^{-1}
            -(A^{(3)}+\ii y I)^{-1}\big)\Omega}
      =\norm{P_{\NN_y}\Omega}^2 .
\end{equation}
For a self-adjoint operator $T$, the spectral theorem gives
\[
 (T+\ii y I)^{-1}=-\ii\int_0^\infty e^{-yt}e^{\ii tT}\,\dd t
\]
as a strong integral. Let $\delta$ be the supremum in
\eqref{eq:gap}. Substitute this formula in \eqref{eq:vacres},
split the integral at $t=1$ and use unitarity on the tail to obtain
\[
 \norm{P_{\NN_y}\Omega}^2
 \le \delta\,y\int_0^1 e^{-yt}\,\dd t
       +2y\int_1^\infty e^{-yt}\,\dd t
 =\delta(1-e^{-y})+2e^{-y}.
\]
By \eqref{eq:projection}, $\delta>0$. This proves
Theorem~\ref{thm:limits}. \qed

\subsection{A Hadamard test on the vacuum}\label{sec:hadamard}
On the finite-dimensional space $P_N\HH$ write
$V_N(t)=e^{-\ii tA_N}|_{P_N\HH}$ and $F_N(t)=\ip{\Omega}{V_N(t)\Omega}$.
For the Hadamard test \cite[\S2.2 of the preprint]{AJL}, adjoin one
ancillary qubit. Its computational basis identifies $\CC^2\otimes P_N\HH$
with $P_N\HH\oplus P_N\HH$.
Starting in $(\Omega,0)$, apply $H\otimes I$, then the controlled
evolution $C_N(t)$, and finally $H\otimes I$, where
\[
 H=\frac{1}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix},
 \qquad C_N(t)=\begin{pmatrix}I&0\\0&V_N(t)\end{pmatrix}.
\]
Let $p_N(t)$ be the probability of measuring the qubit in state $0$.
In the second experiment, apply $V_N(t)$ to $\Omega$ and measure
the orthogonal projection onto $\CC\Omega$. The probability of
returning to the vacuum is $q_N(t)=|F_N(t)|^2$.

\begin{corollary}\label{cor:hadamard}
There is a time $t_*\in(0,1]$ such that for every $r\in\{0,1,2\}$
and $s\in\{3,4,5\}$,
\begin{equation}\label{eq:testgap}
 \begin{aligned}
 \lim_{m\to\infty}|p_{6m+r}(t_*)-p_{6m+s}(t_*)|
    &=\delta/2>0,\\
 \lim_{m\to\infty}|q_{6m+r}(t_*)-q_{6m+s}(t_*)|
    &\ge 11\delta/6 .
 \end{aligned}
\end{equation}
Both limits persist if we replace $V_N(t_*)$ in the two experiments
by a unitary $\widetilde V_N$ on $P_N\HH$ such that
\mbox{$\norm{(\widetilde V_N-V_N(t_*))\Omega}\to0$}.
\end{corollary}

\begin{proof}
The final joint state in the first experiment is
$\tfrac12(\Omega+V_N(t)\Omega,\Omega-V_N(t)\Omega)$. Hence
\[
 p_N(t)=\tfrac14\norm{\Omega+V_N(t)\Omega}^2
       =\tfrac12(1+\re F_N(t)).
\]
The grading $\Gamma_0$ in \eqref{eq:grading} commutes with $P_N$,
fixes $\Omega$ and anticommutes with $A_N$. Conjugating the evolution
by $\Gamma_0$ gives $F_N(t)=F_N(-t)=\overline{F_N(t)}$.
Hence $F_N(t)=2p_N(t)-1$.

By Theorem~\ref{thm:limits}, the two limiting amplitudes
$F^{(j)}(t)=\ip{\Omega}{e^{-\ii tA^{(j)}}\Omega}$, $j=0,3$, are
continuous, real and even. Both take the value $1$ at zero.
Consequently $|F^{(0)}-F^{(3)}|$ attains its positive maximum
$\delta$ on $[-1,1]$ at some $t_*\in(0,1]$. The two groups of
residues in Theorem~\ref{thm:limits} now give the first limit
in \eqref{eq:testgap}.

For $N\ge3$ the normalization of $W$ gives
$\norm{A_N\Omega}^2=\tfrac14\norm{W_{-3}\Omega}^2=1/6$.
By the spectral theorem and $\cos x\ge1-x^2/2$,
\[
 F_N(t)=\ip{\Omega}{\cos(tA_N)\Omega}
 \ge 1-\tfrac12t^2\norm{A_N\Omega}^2\ge 11/12
 \qquad (|t|\le1).
\]
Both limiting amplitudes satisfy the same bound. Factoring the
difference of their squares shows that the second limit equals
$\delta(F^{(0)}(t_*)+F^{(3)}(t_*))\ge 11\delta/6$.

Finally, replacing $V_N(t_*)$ by $\widetilde V_N$ changes the amplitude
by at most $\epsilon_N=\norm{(\widetilde V_N-V_N(t_*))\Omega}$.
Since both amplitudes have modulus at most one, the probabilities
change by at most $\epsilon_N/2$ and $2\epsilon_N$, respectively.
This proves the stability assertion.
\end{proof}

In particular, $r=2$ and $s=3$ give consecutive cutoffs. The
controlled evolution $C_N(t)$ fixes the phase of $V_N(t)$ relative to
the identity branch. The vacuum projection is insensitive to this
phase, so the discrepancy persists even for gates defined up to a
scalar phase. The proof establishes the existence of $t_*$ without
estimating the cost of implementing the gates.

\end{document}